\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,xcolor}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{fancyhdr}
\allowdisplaybreaks
\title{\color{ink}\bfseries Tree-cut matroids from polynomial correlations}
\author{Akram Younso\\{\small Project director and contact}\\{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Assign one linear factor to each side of each cut edge of a tree.
Multiplying the factors at each vertex gives polynomials whose pairwise
signed correlations represent a matroid. We characterize independence
by two families of inequalities in every characteristic and give an
exact minimum-cover formula for rank. We construct a minimum-cut
independence test. Every finite-field representation requires a field
of size quadratic or larger in the number of vertices and exponential
in the number of leaves. In contrast a field with $2n-3$ or more
elements suffices to realize any one specified basis.
\end{abstract}

\section*{What is being represented?}
A tree has only $n-1$ cuts obtained by removing a single edge. We ask how
much information about the $\binom n2$ vertex pairs survives when we
encode each vertex by one choice of linear factor at each cut and each
pair by its antisymmetric correlations. One might expect that it suffices
to count pairs within subtrees. A four-edge example below explains the
second constraint. Our main result is that these two constraints together
detect \emph{every} dependency at the generic point.

There are two distinct field questions. One can choose coefficients after
seeing the desired basis, or insist on a single matrix for all queries.
A field of linear size works in the first problem. In the second, even
a path forces quadratic size and trees with linearly many leaves force
exponential size. We also give a field-free independence algorithm.

\paragraph{Context.}
The signed row construction comes from a determinant for graceful
labelings~\cite{transform}. We supply the needed specialization below.
The polynomial independence theorem of Lovett and the independent work
of Yildiz and Hassibi~\cite{lovett,yh} concern products specified by root
sets. They apply directly on a single rectangle after stripping factors.
For the full family the row is a difference of two products and the
rectangles overlap. The contraction in Section 3 treats this difficulty.
The restriction to leaf pairs after contracting internal edges recovers
the familiar bicircular independence condition~\cite{bic}. Our field
bounds use known results on colorings of permutations, without requiring
a particular representation of that restriction.

\paragraph{Statement.}

Fix an auxiliary tree $S$ on $n=m+1\ge2$ vertices. Work over a field with
independent indeterminates. Give every edge $e$ of $S$ two linear
factors in $z$, one for each component of $S-e$. Write $L_{e,v}$
for the factor on the side of vertex $v$, and $L_{e,f}$ for the
factor on the side containing another edge $f$. Put
\begin{equation*}
 X_v(z)=\prod_e L_{e,v}(z),\qquad
 \mu(X,Y)_d=\sum_{i=0}^{m-d}(X_i Y_{i+d}-X_{i+d}Y_i)
                       \quad(1\le d\le m),
\end{equation*}
using coefficient indices for the two polynomials in the second
formula. Each unordered pair $ij$ gives a row $\mu(X_i,X_j)$,
oriented either way. At the specialization $X_i=z^i$ on a path these
are the signed unit vectors of ordinary lengths.

\textbf{Rank theorem.} There are two types of blocks of pairs.

\par\noindent(1) All pairs in a connected vertex set of $S$.
\par\noindent(2) All pairs between two disjoint connected vertex sets of $S$.

A block on $s$ vertices costs $s-1$. Over the rational function
field in the factors, a set $R$ of rows is independent if and only
if it uses at most the cost of each block inside that block. Its
rank equals the minimum total cost of blocks covering $R$.
The result holds in every characteristic. If a family of selected pairs
contains a dependent subfamily, no choice of the factors in the same
characteristic can make that subfamily independent. Conversely an
independent family may lose rank at particular values of the factors.
This distinction is relevant to the application in Section 6. In particular every forest
is independent. Only simple pairs are needed since a loop gives zero
and repeated pairs are dependent.

For clarity, the conditions concern pairs of vertices, which need
not be edges of $S$. A block contains \emph{every} possible pair of
the indicated kind. Throughout, connectedness of a vertex set means
connectedness of its induced subtree in $S$. Block counts refer to
the selected pairs alone. By generic we mean over the rational function
field in both coefficients of every linear factor, all algebraically
independent over the ground field.

The second type really matters. On the auxiliary path $0,1,2,3,4$
take all four pairs between $\{0,1\}$ and $\{3,4\}$. Every connected
set passes its test. The four rows have rank three. Indeed an interval
seeing all four must also see vertex 2. Intervals meeting just one
vertex on either shore see a forest, and the rectangle itself has cost
three. Any three of the pairs form a tree on the four endpoints.

\textbf{Proof strategy.} A tight rectangle can be replaced by a particularly
short double star. This allows identification of adjacent vertices in
distinct components of a minimal counterexample. In the square case
one dimension is lost. We recover it by a first-order perturbation,
separating the crossing terms from the internal terms by reversal.
The rank formula then follows by combining tight blocks.

\section{The row polynomials}

For $u=z+z^{-1}$ the polynomials
$S_d(u)=(z^{-d}-z^d)/(z^{-1}-z)$ are monic of degree $d-1$. The row
in this basis is
\begin{equation*}
     \sum_d \mu(X,Y)_d S_d(u)
       =\frac{X(z)Y(1/z)-Y(z)X(1/z)}{z^{-1}-z}.                \tag{1}
\end{equation*}
This is also the definition in the smaller dimensions used below.
A common factor $F$ of $X,Y$ multiplies the row by $F(z)F(1/z)$,
a polynomial in $u$.

For a connected set $A$ of order $a$, all vertex polynomials in
$A$ have a common factor from the edges outside $S[A]$. After its
removal they are the same construction on $S[A]$, of degree $a-1$.
This proves the upper bound $a-1$ for the first type of block.

For disjoint connected sets $A,B$ of orders $a,b$ write
$X_i=F_A U_i$ on $A$ and $X_j=F_B V_j$ on $B$ as above. Write
$W^*(z)=z^r W(1/z)$ for reversal at the indicated bound $r$ on
the degree, preserving the bound in products. The numerators in (1),
multiplied by $z^m$, are the difference of the polynomials
\begin{equation*}
               F_A F_B^* U_i V_j^*
\end{equation*}
and their reversals at $2m$. Thus these rows are images, under a
common linear map, of $U_i V_j^*$ of degree at most $a+b-2$.

This map is injective at the generic point. Remove the common
self-reversing product of $L L^*$ from edges outside the minimal
subtree containing both sets. The remaining fixed multiplier $G$
in $F_A F_B^*$ has degree $a+b-2+2l$, where $l\ge1$ is the length
of the joining path. Every internal edge of $A$ or $B$ contributes
one factor, every joining edge two factors from opposite sides, one
reversed. Thus $G$ is coprime to $G^*$. If $GW$ equals its reversal,
$G$ divides $W^*$, impossible for nonzero $W$ of degree at most
$a+b-2$.

We use the polynomial form of the GM--MDS theorem, for instance
Lovett, Theorem 1.7~\cite{lovett}. For products
of $k-1$ distinct factors $z-\lambda$ chosen from a common list of
independent parameters, linear independence holds when every
nonempty sublist of $r$ products has at most $k-r$ shared factors.
Here normalize to monic factors. The roots used on $A$ and $B$
come from disjoint sets of indeterminates, and reversing the factors
on $B$ preserves algebraic independence. For a sublist of pairs let
$A',B'$ be the smallest connected sets containing the respective
endpoints on their sides. The number of shared factors in $U_i V_j^*$
is exactly
\begin{equation*}
              a-|A'|+b-|B'|.
\end{equation*}
An internal edge contributes a shared factor precisely when it is off
the corresponding smaller subtree. The stated test is therefore the
block inequality for $A',B'$ with $k=a+b-1$. For example, if the selected endpoints span all of $A$ but only
one vertex of $B$, the common-factor count is $b-1$ and the predicted
capacity is $a$. This is precisely the number of available pairs in
that star. In general the sublist condition is required for every
sublist, including ones whose two smaller subtrees leave unused
vertices between the endpoints.
This proves sufficiency
\textbf{inside any one block of the second type}, and necessity follows by
the dimension bound. Singleton cases with $k=1$ are immediate. For
characteristic zero one may also lift any nonzero polynomial minor
from a prime field. In the proof below the product assertion before
applying the reversal difference is also needed.

\section{Replacing a tight block}

Call a set of pairs admissible if it passes the two counting tests.
A block is tight for this set when it contains its cost in members.

We first record a closure fact. If two blocks have some possible
pair in common, their union is contained in a block on exactly
the union of their vertex sets. If both are of the first type the
sets meet. If one is of the first type it meets both sides of the
other and again the union is connected. For two blocks of the second
type orient their sides so the shared pair meets corresponding
sides. Take the two connected unions of corresponding sides. They
are either disjoint or have connected union, which gives the claim.

In an admissible set we may replace all members of a tight block by
\textbf{any spanning tree using pairs of that block}, retaining admissibility.
In fact let another block on $W$ meet this block on $V$ in a possible
pair. The original members of the other block outside the replaced
one number at most $|W\cup V|-1-(|V|-1)$ by closure. The new tree
contributes at most $|W\cap V|-1$ pairs inside the other block.
This gives the required bound.

Suppose sufficiency fails. Take a counterexample first with the
fewest vertices of $S$ and then with smallest sum of $S$-distances
over its pairs. In such an example every tight block has its
vertices connected by the members inside it, with the possible
exception of the first-type block consisting of the whole graph.

For a proper connected set the row dimension inside is at most
its cost, and exactly that for the tight set by induction on its
order, after the common factor is removed. Replacing the tight set
by the edges of the induced auxiliary subtree preserves this span
and admissibility. It strictly shortens the sum unless all edges
were already those of the subtree.

For a block between $A,B$, let $x\in A,y\in B$ be the ends of the
shortest joining path. Use the tree joining $x$ to every vertex
of $B$ and $y$ to every vertex of $A$, counting $xy$ once.
This preserves the row span by \S{}1. It also minimizes the distance
sum uniquely. Each joining edge of the auxiliary path contributes
to every distance. For an edge inside $A$ let $C$ be its far
component in $A$, away from $x$. At least $|C|$ pairs use it,
by subtracting the bound for $(A\setminus C)\times B$ from
tightness. The same holds in $B$. The displayed tree attains
all these bounds. Equality forces degree one at every nonroot
on both sides by subtracting child subtree sums, hence forces
all the pairs at $x,y$. This proves the assertion.

\section{Contracting across components}

If $R$ is a forest it is independent. For instance extend it to
a tree and specialize, for $e=vw$, the factor on the $v$ side to
$1-\lambda_w z$ and the one on the $w$ side to $1-\lambda_v z$.
Each $X_v$ then contains exactly the factors indexed by vertices
other than $v$. We give the short specialization
argument here, including its normalization for later use. Number the
vertices from zero. Write $M_i=\prod_{j\ne i}(1-\lambda_j z)$,
$D_i=1-\lambda_i u+\lambda_i^2$ and
$U_i=\lambda_i\prod_{k\ne i}D_k$. The formula for $M_i$ holds because
each edge chooses the endpoint further from $i$. Formula (1) gives
\begin{equation*}
 K_{ij}=(\lambda_j-\lambda_i)\prod_{k\ne i,j}D_k,\qquad
 (1-\lambda_i\lambda_j)K_{ij}=U_j-U_i
\end{equation*}
for the polynomial row. The differences have degree at most $m-1$.
Relative to the rows $U_j-U_0$ for $j>0$, any tree of differences
uses the reduced incidence matrix, with determinant $\tau=\pm1$ by
successive leaf elimination. To evaluate the reference star, the
coefficient determinant of $\prod_{1\le k\le m,k\ne j}D_k$ in rows
$j=1,\ldots,m$ is
$\prod_{1\le i<j\le m}(\lambda_j-\lambda_i)(1-\lambda_i\lambda_j)$.
Indeed for arbitrary $D_i=a_i+b_i u$ the corresponding product
is $\prod_{i<j}(b_i a_j-b_j a_i)$, as follows by evaluating each
row at $-a_i/b_i$ and dividing the diagonal determinant by the
Vandermonde determinant at these points. The resulting identity is
polynomial. Restoring the factors at vertex zero and dividing out
the tree factors gives
\begin{equation*}
 \det K_T=\tau(T)\Delta(\lambda)
   \prod_{i<j,\ ij\notin T}(1-\lambda_i\lambda_j),\qquad
 \Delta(\lambda)=\prod_{i<j}(\lambda_j-\lambda_i).
\end{equation*}
This is nonzero in every characteristic. The same row computation
also explains why cycles vanish in this specialization even though
some of them are independent generically.

Thus the counterexample has a cycle and, with at most $m$ pairs,
is disconnected. There is an edge $e=vw$ of $S$ across different
components of $R$. Identify $v,w$, obtaining $S'=S/e$. No loop or
parallel pair is created in $R$ because $v,w$ lie in different
components. A block after identification lifts to the same type
before it, expanding the identified vertex if present. In that case
its cost increases by one. It could have been tight before the
identification only if it was the whole first-type block, by \S{}2.
Indeed every expanded block of
the stated types contains both $v,w$, and a connected graph of selected
members on it would join their components. A block avoiding the merged
vertex has unchanged cost. Consequently if $|R|<m$ the contracted list is admissible, and if
$|R|=m$ it is admissible after deleting \textbf{any} one pair.

Let $Y_i$ be the vertex polynomials for $S'$, using $Y_v=Y_w$ for
the two original names. Put $F=1-cz$, with $c$ a fresh variable.
Taking both factors of $e$ equal to $F$ makes all $X_i=F Y_i$.
When $|R|<m$ the rows are independent by induction and multiplication
by $F(z)F(1/z)$. A specialization cannot increase generic rank.

Suppose $|R|=m$. Write $A,B$ for the components of $S-e$ and
change the factor on $B$ to $F+\epsilon z$. At zero the row
polynomials are all multiples of $1+c^2-cu$ in degrees at most
$m-1$. Use $m-1$ linear coordinates on that subspace, dividing
by $1+c^2-cu$ and taking the coefficients in the smaller basis.
Extend those coordinates to the whole space and append evaluation
at $u=c+1/c$ as last coordinate. This gives an invertible linear
change independent of $\epsilon$.

Only the derivative of the last column contributes to the coefficient
of $\epsilon$ in the determinant. At $z=c$ the derivative in (1)
is zero for pairs within $A$. Within $B$ it equals
$Y_i(c)Y_j(1/c)-Y_j(c)Y_i(1/c)$ because both ends vary.
For $i\in A,j\in B$ in this orientation it is
\begin{equation*}
                  Y_i(c)Y_j(1/c).
\end{equation*}
Indeed $F(1/c)=0$ and $F(c)c^{-1}=c^{-1}-c$. Its cofactor is, up to
sign, the smaller determinant after deleting $ij$, independent of $c$
and nonzero by induction. At least one pair crosses, since the two
first-type bounds inside $A,B$ sum to $m-1$.

The functions $Y_i(c)Y_j(1/c)$ for the crossing pairs are linearly
independent over the field of the parameters of $S'$. To see this,
strip off the common factors from the other component in each of
$Y_i,Y_j$. The resulting products are precisely the two-side products
of \S{}1 evaluated at the indeterminate $c$, up to a common power of $c$.
The internal factors of $A$ and $B$ remain independent even though
$v,w$ were identified. The second-type tests for the original
crossing pairs supply all the required inequalities. In particular the sum of the crossing contributions
is nonzero.

It remains to exclude cancellation with the internal contributions
from $B$. This last point is essential. For example even
though the factor $F$ vanishes at $1/c$, a pair inside $B$ varies at
both ends and can have a nonzero first variation. Each of the latter is antisymmetric under $c\mapsto 1/c$
and vanishes at $c=1$. The sum of the crossing contributions has
the form $c^{-(m-1)}GW$ with $G$ the product of the fixed factors
on $B$ facing $A$ and the reversals of the fixed factors on $A$
facing $B$. Thus $G,W$ have degree bound $m-1$, $G$ has exact
degree $m-1$, and $G,G^*$ are coprime. If $GW=-G^*W^*$, then
$G$ divides $W^*$, forcing $W$ to be a nonzero scalar times $G^*$.
But $GG^*$ does not vanish at $1$. This argument works also in
characteristic two. The coefficient of $\epsilon$ therefore cannot
vanish. This contradicts the choice of counterexample and finishes
sufficiency.

\section{The rank formula}

Take a maximal independent subset $I$ of $R$. Each pair of $R$
outside $I$ belongs to a tight block for $I$, since adding it
would violate a count. Each pair of $I$ itself lies in a tight
block consisting of that single pair. Two tight blocks sharing
a member of $I$ can be merged to a tight block. Indeed the common
members number at most the size of the vertex intersection minus
one. To verify this bound, for two connected blocks take their
connected intersection. For a connected block and a rectangle
take the rectangle on the two intersections. For two rectangles
match sides according to the common member. Both opposite cross
intersections cannot be nonempty, since two disjoint connected
sets cannot both meet both sides of another disjoint connected
pair in a tree. Each would contain the shortest path between the
latter sides. So all common pairs are in the rectangle on the
corresponding intersections. In all cases the bound follows.
By \S{}2 the union is covered by a block on the union of vertices,
and the two tight counts force that block to be tight.

Merge until each member of $I$ is covered once. The total cost
is then $|I|$, whereas any cover must cost at least $|I|$ by
independence. Each merge reduces the number of blocks and preserves
coverage, including coverage of pairs outside $I$. This proves the formula, with the empty cover
permitted for the empty list.

\section{Factorization on the auxiliary tree itself}

Put $[L,M]=ad-bc$ and $\langle L,M\rangle=ac-bd$ for
$L=a+bz,M=c+dz$. Fix orders of the vertices and of the oriented
edges of $S$. Write $\tau(S)$ for the reduced incidence determinant
deleting the first vertex, with $+1$ at the head. Write $\det X$
for the determinant of vertex coefficient rows in increasing powers.
Then
\begin{equation*}
\begin{aligned}
 \det X&=\pm\prod_{e=vw}[L_{e,v},L_{e,w}]
                 \prod_{e<f}[L_{e,f},L_{f,e}],\\
 \det [\mu(X_v,X_w)]_{e=v\to w}
       &=\tau(S)\det X
                 \prod_{e<f}\langle L_{e,f},L_{f,e}\rangle.     \end{aligned}\tag{2}
\end{equation*}
In the first identity coinciding factors up to scale across the
same edge make the endpoint rows proportional. For different edges
coinciding factors on the facing sides give every row a common
factor, since the two far sides are disjoint. The displayed distinct
irreducible factors exhaust the total degree.

In the second determinant pull out the bracket on each edge. What
remains in row $e$ by (1) is the polynomial
$\prod_{f\ne e}N(L_{f,e})$, where $N(a+bz)=a^2+b^2+ab u$.
First consider independent linear factors in $u$ in place of each
$N$. Again coinciding facing factors give a common divisor in
all rows, including the two omitting one factor each. Their brackets
exhaust the degree. Substituting $N$ uses
$[N(L),N(M)]=[L,M]\langle L,M\rangle$.

To justify the degree argument for the second determinant,
treat the two coefficients of each side factor in $u$ as variables.
Every row has degree $m-1$ in all these variables together, hence the
determinant has degree $m(m-1)$. There are $\binom m2$ facing brackets,
each of degree two. For a fixed pair of edges, each other edge lies
on a side facing at least one of the pair. Thus specializing the
two facing factors to be proportional makes every row divisible by
one common linear factor. The bracket is irreducible, and different
edge pairs give nonassociate brackets. In the first determinant
the same count is $2m+2\binom m2=m(m+1)$.
The constants in the two identities follow from the specialization
in \S{}3. In that specialization $\det M=\Delta(\lambda)$.
For instance column $d$ of $M$ is $(-1)^d$ times the elementary
symmetric function of degree $d$ excluding the row parameter. As a
polynomial in that parameter with symmetric coefficients it is monic
of degree $d$, by division of the full generating series. Column
elimination gives the claimed sign. Every nonedge of $S$ occurs once as the two opposite outer
vertices of a pair of edges, by taking the first and last edges of
its path. Thus the brackets in the first identity give the ordinary
Vandermonde up to sign, and the angle factors in the second are
exactly the nonedge factors of the all-tree transform.

\section{Relevance to integer labels}

The generic criterion lets us change a saturated connected piece to
the auxiliary tree on it, or a saturated rectangle to a double star,
without changing its span. For ordinary ranks take $S$ to be a path
with vertices $0,\ldots,m$ and use the factors $1$ to the left of
each edge and $z$ to its right. Then $X_i=z^i$, an invertible vertex
matrix, and independence requires all lengths distinct. In particular
the generic rank need not survive. On the three-vertex path both
unit edges together give rank one here. More generally, specializing
every half-edge factor to $1$ or $z$ gives a monomial at each vertex
whose exponent changes by at most one along $S$. To get distinct
exponents the diameter must be $m$, so $S$ must be a path and
the exponents have to be monotone on it.

The remaining problem is to find a permutation of the prescribed
tree making this particular specialization retain full rank.
Generic independence for every permutation does not settle it.

\section{A simultaneous polynomial version for leaf distributions}

Here is a related application with a general old basis. Start with
a tree $H$ on $h\ge2$ vertices and an invertible list $Y_0,\ldots,Y_{h-1}$
of polynomials of degree at most $h-1$. Write $D_H(Y)$ for the
determinant of the old rows. Put $m=h+k-1$ with $k\ge1$ and
\begin{equation*}
 F(z)=\prod_{j=1}^k(1-a_j z),\quad X_i=FY_i,\quad
 y=\sum_i t_iY_i,\quad x=Fy.
\end{equation*}
After the old rows $\mu(X_i,X_j)$ on $H$, append the $k$ rows
$\mu(x,Z_j)$ for arbitrary polynomials $Z_j$ of degree at most $m$.
The resulting determinant is
\begin{equation*}
 D_H(Y)\frac{\det[X;Z]}{\det Y}
        \prod_{i<j}(1-a_i a_j)\prod_{j=1}^k y(a_j).            \tag{3}
\end{equation*}
In the product $i<j$ both indices run from $1$ to $k$.
The stack $[X;Z]$ consists of coefficient rows.

For a generic polynomial $x=x_0\prod_{i=1}^m(1-\lambda_i z)$ write
$P_m(x)=x_0^{m-1}\prod_{1\le i<j\le m}(1-\lambda_i\lambda_j)$.
The star specialization of Section 3 gives $\det[\mu(x,V_j)]_{j=1}^m=\det[x;V]P_m(x)$ for arbitrary
rows $V_j$. Indeed take $V_j=M_j$ and $x=x_0 M_0$
with $\lambda_0$ a fresh parameter. Both determinants are alternating
multilinear in the classes of the $V_j$ modulo $x$. Equality on this
basis of the quotient proves it for all lists. The coefficients of a
generic $x$ may be treated this way over a splitting field. We will
only cancel the auxiliary $P$ factors at the generic point. First use $X_1,\ldots,X_{h-1}$ in place of
the old neighbors, then the $Z_j$. The resulting determinant is
$t_0\det[X;Z]P_m(x)$. By (1) the old rows all arise from the same
multiplication by $F(z)F(1/z)$. Replacing the first $h-1$ star
rows by the desired old rows therefore multiplies it by
$D_H(Y)/(t_0\det Y\,P_{h-1}(y))$, using the smaller star formula.
Now
\begin{equation*}
 P_m(Fy)=P_{h-1}(y)\prod_{i<j}(1-a_i a_j)\prod_j y(a_j)
\end{equation*}
by the factorization of $P_m$. This gives (3), first generically
and then by polynomial equality after clearing the basis determinant.

Take $Z_j=z^{h-1+j}$, so the determinant ratio is one. If $D_H(Y)$
is nonzero, varying the $a_j$ over any infinite field gives a full
span of homogeneous degree-$k$ polynomials in the $t_i$. Indeed
choose $h$ distinct evaluation points without reciprocal pairs,
including self-pairs, so that their $h$ evaluation forms are
independent. Repetitions are now allowed in each $k$-tuple of
these points. We get every monomial in a basis of forms up to
a nonzero factor. The old $Y$ can always be chosen by (2).
For fixed invertible $Y$ with $D_H(Y)\ne0$, even a finite field
with $\lfloor q/2\rfloor\ge h$ suffices for this spanning argument.
Indeed take zero and one representative from each two-element orbit
of inversion on the nonzero elements, omitting the fixed points.
The number obtained is $(q-1)/2$ for odd $q$ and $q/2$ for even $q$.
The choice of $Y$ itself can be made using (2) or the specialization
of Section 3 if necessary over an extension.

This is a polynomial analogue of the
simultaneous allocation problem. Actual
placements would require a single distinct rank at each vertex.
For example if the $Y_i=z^{f(i)}$ give an old graceful order and
$k=1$, putting $Z_1=z^q$ for $0\le q\le h$ makes (3) equal to
\begin{equation*}
                 D_H(Y)\,a_1^{h-q}\sum_i t_i a_1^{f(i)}.
\end{equation*}
In particular all parent coefficients are nonzero even with $q$
fixed. Each old row now uses both the old rank and its successor.
The determinant allows different incidences of one vertex to select
different terms. Requiring those choices to agree, with the old
ranks filling the complement of $q$, would force the specific
insertion at $q$, which can fail.

\section{Field size and algorithms}

For the rest of the paper assume $n\ge4$, set $N=\binom n2$, and
write $q$ for the size of a finite field. By representation we mean
any matrix over that field giving precisely the independent sets in
the rank theorem. In a contraction we quotient the vector space by
the span of the contracted elements. An independent contracted list
extends to a basis precisely when the extra vectors project to a basis.

\subsection{A quadratic obstruction for every tree}

Every representation over a finite field of order q satisfies

\[q+1\ge\lceil 2(n-1)^2/9\rceil.\]

Indeed take a centroid v (walk into a component larger than half while
one exists). Its branches have sizes at most $n/2\le 2(n-1)/3$.
Group them into A and B, each of size between one and two thirds of
$n-1$. Take a single branch in this range if possible, otherwise accumulate
branches until the first third is reached. Choose arbitrary spanning
trees within the two groups in the complete graph, with union F of
size $n-3$. Adjoin any two distinct pairs between A and B.

On the vertices other than v this is connected and unicyclic. Every
test involving v passes since a subgraph on t active vertices has
at most t edges. A connected set avoiding v stays within one group.
Thus internal tests and rectangles within a group see a forest, and
rectangles between groups see at most two edges, also a forest.
Contract F and restrict to the cross pairs. Any two are now a basis,
giving the uniform minor of rank two on $|A||B|$ elements. Quotienting
any linear representation by the span of F gives that many distinct
directions in a plane, which has only $q+1$ directions.

\subsection{Almost all pairs survive on a path}

For S the path numbered 0 through $n-1$ we obtain

\[q\ge N-2n+6.\]

Contract all $n-3$ pairs at distance three. Keep every other pair except
the $n-4$ interior pairs $(i,i+2)$, $1\le i\le n-4$. Any two kept pairs together
with the contracted set pass every test. An interval of size $s\ge 3$ has
$s-3$ contracted pairs. Smaller intervals are automatic. Two disjoint
intervals with total size $s$ have at most three contracted pairs across
them, since these pairs straddle a common cut. For $s\ge 6$ this suffices.
For $s=5$ there are at most two by the smaller side. A singleton side is
automatic. In the remaining two-by-two case, two contracted pairs
require intervals $[j,j+1]$ and $[j+3,j+4]$. The other two pairs have
distances two and four, and the former is excluded. Thus the minor is
uniform on $N-2n+7$ points. This is the exact simplification of this
contraction. Each omitted interior pair is parallel to its distance-four
partner by that rectangle, and is a nonloop since adjoining it alone
passes the same tests.

\subsection{An exponential obstruction in the leaf count}

Let $\ell$ be the number of leaves of S and $r=\lfloor \ell/2\rfloor$. Then

\[q-1\ge\chi(\mathcal B_r)=\Omega(1.97^r).\]

Here $\mathcal B_r$ has the $r!$ permutations as vertices.
Two are adjacent if their relative permutation has a single
nontrivial cycle. Write $\chi$ for chromatic number. The displayed
lower bound means a positive absolute constant times $1.97^r$
as $r$ tends to infinity. We will color these permutations by
nonzero field elements.
Contract the tree F of internal edges. The pendant edges are now a
basis, indexed by leaves. Every leaf pair ij is supported on exactly
the basis coordinates i,j. Indeed F together with these two pendant
edges and ij violates the internal test on the nonleaves plus i,j.
Dropping either pendant edge leaves a forest and hence independence.

Every simple cycle on leaves is independent after contraction.
For an internal test with $h\ge1$ nonleaf vertices and $t$ leaves,
at most $h-1$ edges of F and t cycle edges are counted. A test with
no internal vertices is a singleton. For a rectangle with both sides
nonsingletons, each contains an internal vertex, and at most one
tree edge crosses since the sides are connected and disjoint.
Thus at most $1+t$ edges are counted on at least $2+t$ vertices.
Singleton sides always pass. In fact the same argument works for
any pseudoforest on leaves, and the coordinate supports give the
converse by dimension on each component.

Take two disjoint r-sets of leaves I,J. Normalize the cross vectors
to $e_i-g_{ij}e_j$ with nonzero gains. Color a bijection from I to J
by the product of its gains. If two bijections differ on one cycle,
equal colors would force equal products on its two alternating matchings.
This makes the cycle rows singular on their support. Indeed the equations
$x_i=g_{ij} x_j$ propagate a nonzero solution around the cycle exactly
when the products agree. Thus this is a proper coloring, in all
characteristics. More explicitly, on the one alternating cycle
choose a coordinate on the first shore to be one. Propagate across
successive edges by multiplying or dividing by their nonzero gains.
The final coordinate equals the starting one precisely when the two
products agree. The resulting nonzero kernel vector would contradict
independence because the cycle has as many rows as support columns.
Off the cycle the common matching factors cancel. Apply the independence bound of
Coregliano and Jeronimo~\cite{cj} to each
color class, which has size $O(r!/1.97^r)$. This uses the cycle-labeling connection of
Kane, Lovett and Rao~\cite{klr}.
In particular no polynomial field size suffices uniformly over S.

\subsection{Specializing a single basis}

There is a useful refinement. For any prescribed family of $b$
bases a single choice of coefficients realizes all of them if
$q\ge (2m-1)b$. To see this, regard the determinant of each basis
as homogeneous separately in the two coefficients of each side factor.
For one side containing $s$ vertices the degree is the total number
of endpoints there, counted with multiplicity. There are at most $s-1$
internal pairs by the first test, so this number is at most
$m+s-1\le 2m-1$. The product of the $b$ determinants is nonzero and
has individual homogeneous degrees at most $(2m-1)b$. A nonzero
binary form of degree $d$ vanishes at at most $d$ projective points.
Choose one coefficient pair at a time, keeping some nonzero coefficient
of the remaining polynomial nonzero. There are $q+1$ points available
at every step. This argument allows a factor with zero constant term.

If all constant terms must be one, $q>2m$ suffices for one basis in the
cut construction. Normalize the constant term of every linear factor
to one, which preserves generic rank by row scaling. Each slope has
degree at most two per row, hence at most $2m$ in the nonzero determinant
in the given characteristic. Interpolation in each variable gives a
nonzero evaluation. For all bases simultaneously the same proof with
their product gives the crude sufficient condition $q>2m\binom Nm$.
Dependent sets remain dependent by polynomial identities. The quadratic
lower bounds concern simultaneous representation even outside this
construction. Closing the gap is open here.

\subsection{A deterministic independence oracle}

One can separate all the block inequalities with at most $n+\binom n2$
minimum cuts. For each root force it and allow any ancestor-closed set
in S rooted there. For each unordered pair of distinct roots x,y take
the component at x after deleting the first edge on the x-to-y path
and the component at y after deleting the last edge. These are disjoint.
Force both roots and allow ancestor-closed subsets on the respective
sides. This covers all rectangles by taking their closest vertices.
Indeed the unique path from one connected shore to the other has
determined endpoints. Neither shore extends across its first
outgoing edge. Within its allowed component, containing the root
and being closed under taking parents is equivalent to connectedness.

Charge one unit per selected vertex and earn one unit per input pair
internal to the first type of test or crossing the sides in the second.
Use Picard's closure reduction~\cite{picard}.
Give each eligible reward node an incoming unit arc from the source
and implications to both endpoints. Vertices have unit arcs to the sink
and implications to their parent when present. Implications and arcs
forcing roots from the source have capacity $N+n+1$. A minimum cut has
cost equal to the number of eligible rewards minus the maximum net
gain. Including all vertices and rewards costs at most $n$, so
no minimum cut severs an implication. On the source side of such
a cut each chosen vertex costs one and each omitted reward costs one.
Whenever both endpoints are selected the reward can be taken freely
and saves a unit. Thus a source side with $s$ vertices and $k$
eligible pairs selected has gain $k-s$. The off-by-one matters here.
A nonnegative gain detects exactly a violation. Greedy insertion
therefore computes rank or a maximum-weight basis without choosing
any field elements.

\section{Computational checks}

Run \texttt{python verify\_tree\_cut\_rank.py}. The verifier
works in characteristic $2^{31}-1$ for the main tests. For every
auxiliary shape of orders two through six it checks all 199,818
pair sets, comparing row rank to an independent minimum-cost
cover computation and testing both block inequalities. At order
seven it tests all 596,904 sets of six pairs on the eleven
auxiliary shapes. In a separate implementation over the field of
256 elements it tests all 18,692 sets of $n-1$ pairs through order
six, taking the maximum over six parameter choices.

There are 108 direct factorization checks of (2) and 220 first-order
contraction tests, using full determinant interpolation to compare
the coefficient with the cofactor formula of \S{}3. The internal
contribution is nonzero in 51 of them. The 432 checks of (3) use
three characteristics and include singular final matrices.

The second script tests both the block bounds and the projected
directions of the rank-two minors on 92 shapes through order nine
and 13 paths through order sixteen. It compares 5,464 oracle answers
with direct inequalities. It checks supports and permutation colors
also on stars with up to 16 leaves. These computations use particular
parameters. The lower bounds for arbitrary representations follow
from the minor and coloring arguments above.

\section*{Proof status and contributions}
Akram Younso directed the project. AI agents developed the mathematical
arguments, wrote the exposition and implemented the checks. No independent
human verification is claimed. The proofs above are mathematical arguments.
The accompanying Lean file checks counting steps of the tight-block, contraction and field-size arguments. It does not formalize generic rank or polynomial independence. The executable experiments test finite instances.
\paragraph{Reproducibility.}
The \href{https://github.com/Aky-lab/tree-cut-matroids/releases/tag/v1.0}{archived computational supplement, version 1.0},
contains the verification scripts, instructions and scoped formal checks.
The manuscript and TeX source are licensed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.

\section*{Research support}
We welcome support for continued mathematical research, especially
access to computational resources for proof search, independent
verification and formalization. Interested laboratories can contact
the project director at the address above.
\end{document}